\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx,booktabs,adjustbox}
\usepackage{amsthm}
\usepackage[
  hypertexnames=false,colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Two Time Scales in the Spin-Selective Linear Response of a Hubbard Gas},
  pdfauthor={Jiaxu Wen}
]{hyperref}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\ImPart}{Im}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\begin{document}

\title{Two Time Scales in the Spin-Selective Linear Response of a Hubbard Gas}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Provincial Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.0.0, 3 January 2027}

\begin{abstract}
When only the spin-up atoms of a balanced repulsive Hubbard gas are driven, spin-exchange symmetry recovers both particle and spin linear responses from one thermal preparation. At half filling the same interacting Gibbs state yields two different predictions on two time scales. First, on the microscopic hopping scale at every fixed finite positive temperature and repulsion on square and cubic lattices, a strictly positive local bond correlation forces the spin-down current after an up-spin momentum kick to point initially against the kick, with an impulse curvature difference that starts at third order in weak repulsion (second order with reversed sign at fixed nonzero doping). Second, in the bulk-first cubic weak-coupling kinetic limit at every finite scaled collision time, both the leading spin-down current and spin-down density vanish identically because the two linearized collision generators coincide on the entire reflection-even subspace reached by ordinary density and current probes, while the reflection-odd energy and heat sector remains dormant. At fixed nonzero doping the kinetic spin current decays faster initially and has a smaller Laplace integral than the particle current, an ordering that persists in a controlled shrinking near-dc Abel window. Particle density can still outlive spin density through coupling to heat. Modulating up-spin bond hopping alongside the site potential preserves the leading initial densities and the diffusive spin signal. When the mixed particle-heat rates straddle the spin rate, two biases select pure modes with opposite spin-down signs at a common diffusion time. At 0.20 particles per spin and \(k_{\mathrm{B}}T/J=1.208\), our cubic quadrature predicts down-spin fractions of \(+3.7\%\) and \(-5.5\%\) of the initial up-spin grating at one spin diffusion time.
\end{abstract}
\maketitle

\section{Physical Question and One-Preparation Readout}

How does the undriven spin species respond when a single linear perturbation drives only the spin-up component of an interacting, spin-balanced Hubbard gas? Comparing spin and particle transport is central to strongly correlated lattice gases, where spin can redistribute through a Mott background while total density barely moves. Yet existing experiments probe inequivalent regimes and preparations: spin-gradient release in a half-filled two-dimensional box~\cite{Nichols2019}, particle-grating decay in a doped two-dimensional gas~\cite{Brown2019}, and center-of-mass oscillation of a trapped three-dimensional cloud~\cite{Anderson2019}. Finite-temperature square-lattice computations likewise reveal low-frequency separation of spin and charge conductivities upon cooling~\cite{Ulaga2021,Pham2026} and thermoelectric shifts in inferred particle diffusion~\cite{Ulaga2023}.

Driving only the spin-up component in a spin-balanced equilibrium state measures both transport channels simultaneously without changing the temperature, interaction, or geometry. On two distinct time scales, however, this single interacting Gibbs preparation yields strikingly different behavior at half filling. On the microscopic hopping scale at fixed repulsion \(U>0\) and temperature \(0<k_{\mathrm{B}}T<\infty\), the spin-down current induced by an up-spin momentum kick always starts \emph{opposite} to the kick. On the weak-coupling cubic kinetic scale \(t\sim \hbar J/U^2\), by contrast, the leading spin-down current and density responses \emph{vanish identically} at every finite collision time. Explaining how both predictions hold simultaneously---and determining how doping, lattice dimension, conserved-mode mixing, and the order of limits govern the spin-down signal---is the subject of this work. Complete technical proofs and numerical protocols appear in the Supplemental Material.

Consider the repulsive single-band Hubbard model on a periodic hypercubic lattice of even side at least six in dimension \(d\in\{2,3\}\) (and its bulk limit), with real nearest-neighbor hopping \(J\), repulsion \(U>0\), and lattice spacing \(a\). Working in hopping units with \(\lambda=U/J>0\), inverse temperature \(\beta=J/(k_{\mathrm{B}}T)\in(0,\infty)\), dimensionless hopping time \(s=Jt/\hbar\), and dimensionless crystal momentum \(q=a q_{\mathrm{lab}}\), the grand-canonical Hamiltonian is
\begin{align}
H &= -\sum_{\langle i,j\rangle,\sigma}
\bigl(c^\dagger_{i\sigma}c_{j\sigma}+\mathrm{h.c.}\bigr)
+\lambda\sum_i\bigl(n_{i\uparrow}-\tfrac12\bigr)\bigl(n_{i\downarrow}-\tfrac12\bigr)
\notag\\
&\quad -\mu_*\sum_i(n_{ic}-1).
\label{eq:H}
\end{align}
Here \(n_{c,s}=n_\uparrow\pm n_\downarrow\) denote the particle and spin densities, and \(j_{c,s}=j_\uparrow\pm j_\downarrow\) are the extensive currents along \(x\), with \(j_\sigma=\sum_k v(k)n_{k\sigma}\), band velocity \(v(k)=2\sin k_x\), and dispersion \(e(k)=-2\sum_{l=1}^d\cos k_l\). Note that our spin operator \(n_s\) is twice \(S^z\): converting to \(S^z\) and its conjugate field divides both spin susceptibility and spin conductivity by four while leaving spin diffusivity unchanged. Mass flux is atomic mass \(m\) times number flux, so a conductivity relating mass flux to acceleration carries a factor \(m^2\) relative to number flux per force per atom.

A crucial symmetry distinction runs through the entire analysis: \emph{balanced populations} versus \emph{half filling}. Because Eq.~\eqref{eq:H} has equal chemical potentials for the two spins, the periodic Gibbs state with per-spin filling \(r\in(0,1)\) (total filling \(n=2r\), zero mean magnetization) is invariant under spin exchange (\(\uparrow\leftrightarrow\downarrow\)). Spin exchange kills the mixed particle-spin linear response and decouples spin from scalar heat at any balanced filling. \emph{Half filling} is the special point \(\mu_*=0\) (\(r=1/2\), \(n=1\)), where the band and the free Fermi weight have a momentum-space reflection symmetry \(Rk=\Pi-k\) (\(\Pi=(\pi,\dots,\pi)\)) on the kinetic scale.

The related square-lattice equivalence of spin and charge dynamics in Ref.~\cite{Zhai} (theorem and Eqs.~(6)--(13)) pairs symmetry-related initial states. Transforming down spins alone exchanges spin and centered particle densities but reverses the sign of the interaction. Staggering both species next maps the half-filled Hamiltonian to its negative, reversing the sign of the inverse temperature in the Gibbs weight.

We analyze two separate linear-response protocols applied to the balanced interacting Gibbs state:
\begin{itemize}
\item \emph{Uniform momentum kick.} Apply an instantaneous uniform kick \(\epsilon\) (in lattice units) to the spin-up component only. Let \(I_c(s)\) and \(I_s(s)\) denote the current responses per site to unit common and opposite kicks, respectively, including the instantaneous diamagnetic band response.
\item \emph{Released density grating.} Equilibrate under the static up-spin potential \(-\epsilon\sum_i\cos(q\cdot i)\,n_{i\uparrow}\) and switch the field off at \(s=0\). Let \(R_c(q,s)\) and \(R_s(q,s)\) denote the resulting Fourier amplitudes per unit field for probes coupled to \(n_c\) and \(n_s\), normalized by the spatial norm of the cosine mode, with static susceptibilities \(X_\alpha(q)=R_\alpha(q,0)\).
\end{itemize}
Because the up-only source is half the sum of the common and opposite sources and spin exchange eliminates cross terms, the induced spin-down current and density derivatives per site obey
\begin{align}
\frac{\delta\langle j_\downarrow(s)\rangle}{V\epsilon}
&=\frac{I_c(s)-I_s(s)}{4},
\notag\\
\frac{\delta n_\downarrow(q,s)}{\epsilon}
&=\frac{R_c(q,s)-R_s(q,s)}{4},
\label{eq:readout}
\end{align}
where \(V\) is the number of lattice sites and both quotients denote linear-response derivatives at \(\epsilon=0\). Each species density includes doubly occupied sites. The cross current is a spin-drag observable, as in the Hubbard-chain transconductance of Louis and Gros~\cite{Louis} (Sec.~II). For a one-dimensional interaction quench, Berdanier, Scaffidi, and Moore~\cite{Berdanier} found vanishing second-order charge drag at half filling alongside nonzero thermal drag. Here the kick acts on a gas already equilibrated with the interaction. A positive spin-down current and a negative spin-down density excursion at the original crest can arise from the same ordering of relaxation rates.

\section{Microscopic Short-Time Sign and Matsubara Bounds at Fixed Repulsion}

At fixed repulsion \(\lambda>0\), the uniform current commutes with free hopping but \emph{not} with the on-site interaction whenever one species hops across a bond whose opposite-spin occupations differ at its two ends. In particular, the claim in Ref.~\cite{Carmelo2026} (p.~165109-3, between Eqs.~(5) and~(6)) that the interaction commutes with both particle and spin currents fails for the single-band Hubbard model of their Eqs.~(22)--(24), even within the balanced half-filled zero-magnetization sector on a periodic torus. Hopping an up atom from a singly occupied site to a down-occupied neighbor changes the interaction energy by \(U\); Supplemental Material Sec.~A1 computes this nonzero commutator explicitly (Eq.~(A2)) and evaluates its exact half-filled zero-magnetization sector trace, \(V^{-1}\tr_0([H,j_{c,s}]^\dagger[H,j_{c,s}])=2\lambda^2[V/(2V-2)]^2\). Meanwhile, the bipartite multiplet relations in Ref.~\cite{Carmelo2026}, Secs.~II\,B and III\,A, Eqs.~(12) and~(16)--(19), constrain \emph{diagonal} eigenstate expectation values, whereas the optical second moment probes strictly unequal-energy transitions and discards all zero-frequency blocks.

Define minus the \(x\)-axis hopping energy per site by \(K_x=V^{-1}\sum_{b\parallel x,\sigma}\langle B_{b\sigma}\rangle\), where \(B_{ij,\sigma}=c^\dagger_{i\sigma}c_{j\sigma}+\mathrm{h.c.}\), and let \(A_{i\sigma}=i[j_\sigma,n_{i\sigma}]\) be the difference of the two real axial bond hoppings meeting site \(i\). Let \(X_\alpha(q,i\nu)\) be the connected imaginary-time density correlation per site integrated over one thermal period at bosonic Matsubara frequency \(\nu=2\pi m'/\beta\), and let \(\sigma_\alpha(i\nu)\) be the corresponding Matsubara current conductivity.

\begin{theorem}[Fixed-\(U\) half-filled microscopic sign and Matsubara bounds, \(d=2,3\)]
\label{thm:micro}
Consider Hamiltonian~\eqref{eq:H} on periodic hypercubes of even side at least six in dimension \(d\in\{2,3\}\) at fixed \(\lambda>0\) and \(0<\beta<\infty\).
\begin{enumerate}
\item At any balanced filling \(r\in(0,1)\), the impulse response has a volume-independent short-time expansion
\begin{align}
I_\alpha(s) &= K_x-\tfrac12 M_\alpha s^2+O(s^4),
\notag\\ M_\alpha &= V^{-1}\langle[j_\alpha,[H,j_\alpha]]\rangle,
\notag\\
M_c-M_s &= 4\lambda B_*,\qquad
B_* = \langle A_{0\uparrow}A_{0\downarrow}\rangle,
\label{eq:impulse}
\end{align}
with common integrated optical weight \(\pi K_x\). At half filling (\(\mu_*=0\)), \(B_*\) satisfies a strictly positive lower bound uniform in \(V\), hence \(B_*>0\) along every periodic bulk Gibbs limit without assuming uniqueness of the thermal phase. Consequently, after an up-spin kick the spin-down current begins strictly negative as \(-\frac12\lambda B_* s^2+O(s^4)\), and a constant force switched on at \(s=0\) produces a cubic negative cross response.
\item At half filling (\(\mu_*=0\)), for every wave vector \(q\) and every bosonic Matsubara frequency \(\nu=2\pi m'/\beta\) (including \(\nu=0\)),
\begin{equation}
X_c(q,i\nu)\le\frac{X_s(q,i\nu)}{1+\lambda X_s(q,i\nu)},
\label{eq:matsubara}
\end{equation}
and for all positive Matsubara frequencies, \(\sigma_s(i\nu)\ge\sigma_c(i\nu)\).
\item At any balanced filling, both released grating curvatures coincide at \(s=0\): \(-R_\alpha''(q,0)=K_q=2\sum_{l=1}^d(1-\cos q_l)K_l\), so the quadratic change of the unnormalized down density cancels. For normalized contrasts \(R_\alpha/X_\alpha\) at \(q\neq 0\) with finite positive susceptibilities, Eq.~\eqref{eq:matsubara} implies that at half filling the downward particle curvature exceeds the spin curvature by \(K_q(X_c^{-1}-X_s^{-1})\ge\lambda K_q\); away from half filling, \(X_c^{-1}-X_s^{-1}=\lambda+O(\lambda^2)\) as \(\lambda\to 0\).
\end{enumerate}
\end{theorem}

\emph{Decisive proof idea} (Supplemental Material Secs.~A1--A3).---Earlier static susceptibility bounds by Kubo and Kishi~\cite{KuboKishi1990} and Kubo~\cite{KuboRepo} (pp.~523--524, Theorems~1--2) bounded \(X_c\) from above by \(1/\lambda\); here we retain the spin response inside Eq.~\eqref{eq:matsubara} and extract strictness of \(B_*\) uniformly in \(V\) from a single real auxiliary-field representation. At half filling, writing the interaction up to a constant as \(-\frac12\lambda\sum_i(n_{i\uparrow}-n_{i\downarrow})^2\), inserting a real Gaussian field per site and imaginary-time slice, and applying the staggered particle-hole transformation to down spins alone leaves the real hopping unchanged while mapping \(n_{i\uparrow}-n_{i\downarrow}\) to the sum of centered occupations. Conditional on the field, both species have identical real traces and identical real bond amplitudes \(a\), so \(B_*=\mathbb{E}[a^2]\ge 0\), while Gaussian integration by parts gives the Gram matrix of the white-noise variable and the conditional density (Eq.~(A4)), yielding Eq.~\eqref{eq:matsubara} and \(\sigma_s(i\nu)\ge\sigma_c(i\nu)\).

The nontrivial obstacle is proving that \(B_*\) stays strictly bounded away from zero in the bulk limit without assuming phase uniqueness. First, convexity of the pressure in a hopping scale factor and a decoupled covering-dimer Gibbs trial state yield a volume-independent strictly positive lower bound on the mean single-spin bond hopping. Second, taking the alternating sum of the four imaginary-time orderings of two transformed centered densities \(D_0',D_{e_x}'\) around \(A_{0\uparrow}\) isolates that bond hopping, and averaging over narrow time windows \([0,\epsilon]\) and \([\beta-\epsilon,\beta]\) shifts the expectation by only \(O(\epsilon)\) uniformly in \(V\). Third, two-site Gaussian integration by parts turns those density insertions into field averages \(Z_0',Z_{e_x}'\) with bounded fourth moment, so Cauchy--Schwarz gives a uniform positive lower bound on \(B_*=\mathbb{E}[a^2]\).

\begin{proposition}[Microscopic sign boundary under doping, \(d=2,3\)]
\label{prop:sign}
In the bulk limit of Eq.~\eqref{eq:H} in \(d\in\{2,3\}\) at balanced total filling \(n=1+\Delta n\in(0,2)\), the bond correlation expands at fixed \(\beta\in(0,\infty)\) as
\[
B_* = -\lambda a_\beta(\Delta n)^2+\lambda^2 b_\beta
+O_\beta\bigl(\lambda(\Delta n)^4+\lambda^2(\Delta n)^2+\lambda^3\bigr),
\]
with strictly positive free-fermion coefficients \(a_\beta,b_\beta>0\) defined in Eq.~(A6) of the Supplemental Material. Hence \(M_c-M_s\) begins at \(O(\lambda^3)\) at half filling (\(\Delta n=0\)) but at \(O(\lambda^2)\) with opposite sign at fixed nonzero doping. The nearby zero locus \(B_*=0\) satisfies
\begin{equation}
|\Delta n|_{\mathrm{flip}}=
\begin{cases}
\sqrt{\lambda b_\beta/a_\beta}\,\bigl[1+O_\beta(\lambda)\bigr],
 & \lambda\to 0,\quad \beta\ \text{fixed},\\[2pt]
\sqrt{\lambda\beta/6}\,\bigl[1+O_\lambda(\beta)\bigr],
 & \beta\to 0,\quad \lambda\ \text{fixed}.
\end{cases}
\label{eq:flip}
\end{equation}
In either asymptotic regime, on compact interior filling intervals the initial spin-down current after an up-spin kick is negative for \(|\Delta n|<|\Delta n|_{\mathrm{flip}}\) and positive for \(|\Delta n|>|\Delta n|_{\mathrm{flip}}\).
\end{proposition}

\emph{Proof idea and finite-temperature sensitivity} (Supplemental Material Secs.~A4 and~D1).---In the free state the one-spin mean of \(A\) vanishes identically, so inserting one interaction produces \(-\lambda\sum_i\int_0^\beta F_i(t;\Delta n)^2\,dt\le 0\), which is strictly negative away from half filling and vanishes at \(\Delta n=0\) by particle-hole symmetry; two insertions then produce \(+\lambda^2 b_\beta>0\). Thermal analyticity from the tree expansion in Supplemental Material Sec.~K2 (valid in both \(d=2\) and \(d=3\)) and a high-temperature polymer expansion yield Eq.~\eqref{eq:flip} via the implicit function theorem, with matching overlap \(a_\beta\sim\beta^3/8\) and \(b_\beta\sim\beta^4/48\) as \(\beta\to 0\) (verified also by exact integer traces on an open three-site chain in Sec.~D1). Note that Eq.~\eqref{eq:flip} compares \emph{different equilibrium preparations} as filling varies; it does not predict a zero in time at a single fixed filling. Moreover, finite-temperature band structure shifts the boundary substantially: for the cubic band at \(k_{\mathrm{B}}T/J=1.20782749\), free-fermion quadrature gives \(\sqrt{b_\beta/a_\beta}=0.282350\) (Sec.~D1), whereas the high-temperature coefficient \(\sqrt{\beta/6}=0.37147\) predicts the wrong sign at \(|\Delta n|=0.32\sqrt{\lambda}\) for sufficiently small \(\lambda\).

\section{Cubic Weak-Coupling Kinetic Limit, Half-Filled Cancellation, and Inverse Ordering}

We now turn to the kinetic collision time scale on the cubic lattice (\(d=3\)). The order of limits is essential: first take the bulk limit \(V\to\infty\) and the linear-response derivative \(\epsilon\to 0\) of the \emph{interacting} Gibbs state~\eqref{eq:H}, then send \(\lambda\to 0^+\) at fixed temperature \(0<\beta<\infty\) and fixed balanced per-spin density \(0<r<1\), holding the scaled collision time \(\tau=\lambda^2 s\) and scaled wave vector \(\kappa=q/\lambda^2\) (or \(q=\lambda^2 h e_x\)) on compact sets. Let \(f(k)=(1+\exp[\beta(e(k)-\mu)])^{-1}\) be the \emph{free} Fermi distribution at the same density \(\int f\,dk=r\), where \(dk=d^3k/(2\pi)^3\) on \(\mathbb{T}^3\). Put \(w=f(1-f)\), \(g=\sqrt{w}\), \(W=\int w\,dk\), and \((u,b)_w=\int \bar u\, b\, w\,dk\).

For smooth tests \(b\) on \(\mathbb{T}^3\), let \(O_{\alpha,q}(b)=\sum_{k,a}d_{\alpha a}b(k):c^\dagger_{k+q/2,a}c_{k-q/2,a}:\) with \(d_c=(1,1)\), \(d_s=(1,-1)\), and true interacting mean subtracted, and write \((X,Y(s))_{\mathrm{can}}\) for the connected bulk canonical correlation per site integrated over one thermal period \([0,\beta]\).

\emph{What was known and the decisive microscopic obstacles.}---While the Hubbard--Boltzmann collision law is well established~\cite{Anderson2019,Fuerst2013} and the spatially homogeneous matrix equation is well posed for nearest-neighbor hopping in \(d\ge3\)~\cite{LMS} (Theorems~2.2--2.4, Proposition~A.1), deriving the linearized equation microscopically from a positive-temperature \emph{interacting} Gibbs preparation in \(d=3\) requires several steps beyond these results. The homogeneous first variation in Ref.~\cite{Wen2026Kinetic} (Table~I, Eq.~(5), and Supplement~S01) and the spin-grating reversal and rotating-echo analysis in Ref.~\cite{Wen2027Echo} (Theorem~1 and Supplement~A2--A6) start from stationary infinite-temperature product states. The homogeneous calculation differentiates about a constant occupation matrix \(0<P<I\) before weak coupling. The echo calculation treats spin fugacities and a bounded number of affine drive segments with \(\|q\|_\infty+\mathrm{Var}(q)=O(\lambda)\) on bounded kinetic intervals. Madsen, Nam, Spohn, and Tran~\cite{Madsen2026} (Theorem~2.2) derive a phase-corrected single-field two-point function for \(d\ge4\) and short kinetic times under their potential, clustering and dispersion assumptions; here we work in \(d=3\) for bilinear density and current observables, whose gain terms---not merely one-particle lifetimes~\cite{Kovacevic2025}---govern the channel difference across all finite scaled times. In the interacting finite-temperature Gibbs state, thermal cumulants couple all operator degrees and generate an \(O(\lambda^2)\) diagonal energy shift \(H_n\) on higher-degree operators---precisely on the kinetic scale \(\delta=\lambda^2\) being resolved---alongside contact terms carrying an apparent factor \(1/\lambda\).

\begin{theorem}[Cubic weak-coupling kinetic limit, diffusive window, and near-dc Abel window, \(d=3\)]
\label{thm:kinetic}
Let \(H\) be the cubic (\(d=3\)) Hamiltonian~\eqref{eq:H} at fixed \(0<\beta<\infty\) and balanced per-spin density \(0<r<1\) (or fixed free chemical potential \(\mu\) with \(O(\lambda)\) density change). Take the bulk limit \(V\to\infty\) and the linear-response derivative first, then \(\lambda\to 0^+\) with \(\delta=\lambda^2\), \(L=1+|\log\delta|\), \(s=\tau/\delta\), and \(q=\delta\kappa\).
\begin{enumerate}
\item \emph{Finite kinetic times.} For smooth tests \(b,b'\), the bulk canonical correlation converges uniformly on compact sets of \(\tau\ge 0\) and \(\kappa\in\mathbb{R}^3\) to \(2\beta(b,e^{\tau(i\kappa\cdot v-K_\alpha)}b')_w\) (Eq.~(K1)), where \(v=\nabla e\) in a dot product and \(v=2\sin k_x\) otherwise. In particular, with \(q=\lambda^2 h e_x\),
\begin{align}
I_\alpha(s) &\longrightarrow 2\beta C_\alpha(\tau),
\notag\\ C_\alpha(\tau) &= (v,e^{-\tau K_\alpha}v)_w,
\notag\\
R_\alpha(q,s) &\longrightarrow 2\beta W F_\alpha(h,\tau),
\notag\\ F_\alpha(h,\tau) &= \frac{(1,e^{\tau(ihv-K_\alpha)}1)_w}{W},
\label{eq:kinetic}
\end{align}
uniformly on compact \((\tau,h)\), together with weak convergence of the rescaled correlation spectra. Here, for opposite-spin scattering \(1,2\to 3,4\) on \(\mathbb{T}^3\) with momentum-conserving normalized measure \(d\mu_{\mathrm{mom}}\) modulo \(2\pi\mathbb{Z}^3\) (including normal and Umklapp events~\cite{Anderson2019,Fuerst2013}) and energy mismatch \(\Omega=e_1+e_2-e_3-e_4\), the linearized collision forms \(K_c,K_s\) on \(L^2(\mathbb{T}^3,w\,dk)\) are
\begin{align}
\Delta_{c,s}\phi &= \phi_1-\phi_3\mathbin{\pm}(\phi_2-\phi_4),
\notag\\
(\phi,K_\alpha\phi)_w &= \frac{\pi}{2}\int d\mu_{\mathrm{mom}}\,\delta_{\mathbb{R}}(\Omega)
\Bigl(\prod_{m=1}^4 g_m\Bigr)|\Delta_\alpha\phi|^2.
\label{eq:collision}
\end{align}
\item \emph{Joint diffusive window.} For \(\kappa=h e_x\) and \(\tau=\theta/h^2\), the diffusive density limits of Theorem~\ref{thm:diffusive} below---including the energy-biased preparation~\eqref{eq:bias_H}---hold uniformly on compact \(\theta\ge 0\) both as the iterated limit \(h\to 0\) after \(\lambda\to 0^+\) and jointly as \(h\downarrow 0,\ \lambda\to 0^+\) provided \(h^2\log\log(1/\lambda)\to\infty\).
\item \emph{Controlled near-dc Abel window.} For any smooth uniform inversion-odd vertex \(b\) and any joint path \(z\downarrow 0,\ \lambda\to 0^+\) satisfying \(z\log\log(1/\lambda)\to\infty\) (physical Abel width \(zU^2/(\hbar J)\)),
\[
\begin{aligned}&\int_0^\infty e^{-z\tau}
\bigl(O_{\alpha,0}(b),O_{\alpha,0}(b;\tau/\lambda^2)\bigr)_{\mathrm{can}}\,d\tau
\\ &\qquad\longrightarrow 2\beta\bigl(b,K_\alpha^{-1}b\bigr)_w,\end{aligned}
\]
with error \(O(z+(z\log L)^{-1/2}+\delta^\gamma/z^2)\) for a constant \(\gamma>0\) (Eq.~(K11)).
\end{enumerate}
\end{theorem}

\begin{remark}[Scope of the Abel window and dimension]
Theorem~\ref{thm:kinetic}(3) requires \(z\log\log(1/\lambda)\to\infty\) and loses control if \(z\to 0\) is taken first at fixed \(U>0\); it is a shrinking-window weak-coupling limit, not a fixed-coupling dc theorem (see Sec.~\ref{sec:freq}). Likewise, the cubic three-particle phase decay driving the return estimates does not carry over to the analogous absolute two-axis bound on the square lattice (\(d=2\)), where deriving the collision equation microscopically remains open.
\end{remark}

\emph{Decisive proof ideas of the kinetic derivation} (Supplemental Material Secs.~K1--K6, Eqs.~(K2)--(K11)).---We resolve the interacting Gibbs problem via a finite hierarchy of orthogonalized thermal Wick operators through level \(P+2\) (\(2n\) letters at level \(n\)) with \(P=\lceil(1+|\log\lambda^2|)^2\rceil\), endowed with the midpoint inner product \((X,Y)_m=V^{-1}\Tr(\rho^{1/2}X^\dagger\rho^{1/2}Y)\). Splitting the Gibbs weight symmetrically gives particle and hole contractions the identical normalization \(g=\sqrt{f(1-f)}\), which makes the principal-value part of the first return cancel even \emph{off shell}; meanwhile, converting between midpoint and canonical spectral measures costs at most \(O_\beta((|q|+\lambda)^2)\) uniformly in all real times (Sec.~K6).

The bulk limit of the canonical correlation at fixed physical time follows from the Lieb--Robinson bound for even lattice fermion observables~\cite{Nachtergaele2018} (Theorem~3.1(i)) together with thermal clustering. On the growing operator string, non-Gaussian thermal Wick words \(W_\lambda\) (internal blocks removed) satisfy the cumulant bound \((Cl)^{Cl}|\lambda|^{l-1}\) (Eq.~(K2)) via a finite-temperature forest-interpolation tree expansion~\cite{DeRoeck2017} (Secs.~3--4 and Appendix~A), keeping the Gram operator close to the identity, \(G^W=1+\lambda E+O(\lambda^2 p(P))\) (Eq.~(K3)). Orthogonalizing by degree in monic coordinates \(Y\) makes the Liouvillian \(\mathcal{L}=[H,\cdot]\) strictly tridiagonal with raising block \(\lambda C_n\) (Eq.~(K4)), lowering block \(\lambda G_n^{-1}C_n^*G_{n+1}\), and diagonal block
\[
D_n+\lambda B_n^\lambda+\lambda^2(T_{n+1}C_n-C_{n-1}T_n)+O(\lambda^3 p(P))
\]
(Eq.~(K5)). At level \(n=1\), antiunitary conjugation combined with spatial inversion forces \(T_2 C_1=0\) at \(q=0\) (and \(O(|q|)\) nearby), while the contact \(B_1^\lambda\) is also \(O(|q|)\). For \(2\le n\le N=\lfloor L^{1/4}\rfloor^2\ll P\), we decompose \(T_{n+1}C_n\) into a smooth real one-letter drift \(H_n\) (\(\|H_n\|_{C^1}\le Cn\)) plus integral overlaps, and \emph{retain} \(-iH_n\) directly inside the trial resolvent denominators \(b_n=z+\Sigma_n+\eta_n-iH_n\) (Eq.~(K6)), where \(\Sigma_n\) is the sum of one-letter self-energies. Above the controlled truncation degree \(N\), we switch to real polynomial widths \(b_n=m_n\), inducing geometric decay \(\|f_{N+k}\|\le 2^{-k}\|f_N\|\) that absorbs \(H_n\) into the contracting tail and suppresses upper leakage at \(P\).

Three technical mechanisms close the resolvent comparison:
\begin{enumerate}
\item \emph{Cubic returns (Eq.~(K7)).} The cubic triple characteristic function decays as \(O((1+|t|)^{-3/2}\log^{3/2}(2+|t|))\), giving \(C^{1/30}\) regularity of \(f_1\) and bounding all non-immediate returns through \(N\) via a five-case analysis: immediate returns, mixed-branch returns (controlled by an explicit two-variable Jacobian in \((D_{j-1},D_{n+1})\) with bounded Laurent preimage multiplicity), and intact-triple or level-2 returns (canceled by lower-half-plane pole integration).
\item \emph{Pair marginals, metric errors, and contacts (Eq.~(K8)).} Tracking the \(L^{5/2}\) pair-sum marginals \(\mathcal{H}_n\) against the pair-density majorant \(w_*\) bounds all two-to-two kernels, triple joins, metric corrections, and non-diagonal overlaps in Eq.~(K5). Crucially, the contact term \(B_n^\lambda f_n/\lambda\) is \emph{not} bounded naively by dropping \(\lambda\); instead it is paired against the exact adjoint resolvent \(y=z(z+i\mathcal{L}/\delta)^{-1}Y_1(u')\) by splitting the pair-sum domain at \(w_*\le B\) versus \(w_*>B\) with \(B=\lambda^{-1/2}\), gaining a positive power of \(\delta\).
\item \emph{Flux absorption and mixed spectral tails (Eqs.~(K9)--(K11)).} Decreasing flux weights \(P'_n\) and bounded absorption \(\eta_n\) close the explicit resolvent error \(O((z\log L)^{-1/2}+\delta^{\gamma'}/z)\) (Eq.~(K9)), which sharpens for diagonal inversion-odd tests to Eq.~(K11) via the kinetic spectral gap. For the energy-biased grating~\eqref{eq:bias_H}, whose spin-energy component can retain fast-frequency weight, the total-variation bound \(|\mu_{db}|(E)\le \mu_{dd}(E)^{1/2}\|b\|_{\mathrm{thermal}}\) (Eq.~(K10)) proves tightness of the mixed spectral measure on the diffusive scale.
\end{enumerate}

We now compare the two channels on the cubic kinetic scale. Orienting each collision as \(k,l+p\to k+p,l\) fixes the transferred momentum \(p\) and energy \(u=e(k+p)-e(k)\). Conditional on \((p,u)\), the two oriented increments \(\phi(k+p)-\phi(k)\) and \(\phi(l+p)-\phi(l)\) carry identical independent weights; particle current subtracts them while spin current adds them. For balanced constant occupations partner reflection gives equality of the two generators on the reflection-even sector~\cite{Wen2027Echo} (Supplement~A3); the finite-temperature half-filled initial projections also agree there (Supplement~C3). We now determine the full thermal channel difference and its null space. Subtracting the quadratic forms in Eq.~\eqref{eq:collision} yields a nonnegative factorization.

\begin{theorem}[Channel factorization, half-filled cancellation, dormant \(R\)-odd sector, and strict inverse ordering, \(d=3\)]
\label{thm:channel}
For the cubic linearized collision operators \(K_c,K_s\) at fixed \(0<\beta<\infty\) and \(0<r<1\):
\begin{enumerate}
\item \emph{Positive factorization.} With the transfer operator \(\mathcal{A}:L^2(\mathbb{T}^3,w\,dk)\to L^2(\mathbb{T}^3\times\mathbb{R},dp\,du)\) defined by
\begin{align}
\mathcal{A}\phi(p,u) &= \int dk\,g(k)g(k+p)\,\delta_{\mathbb{R}}\bigl(u-e(k+p)+e(k)\bigr)
\notag\\
&\quad\times\bigl[\phi(k+p)-\phi(k)\bigr],
\notag\\
K_s-K_c &= 2\pi\,\mathcal{A}^*\mathcal{A}\ge 0.
\label{eq:factor}
\end{align}
The collision kernels are \(\ker K_c=\mathrm{span}\{1,e\}\) and \(\ker K_s=\mathrm{span}\{1\}\), each with a positive spectral gap on its orthogonal complement.
\item \emph{Half-filled \(R\)-even cancellation and dormant \(R\)-odd sector.} At half filling (\(\mu=0\)), the reflection \(Rk=\Pi-k\) preserves \(g\) and \(v\) while reversing \(e\), and commutes with both streaming \(ihv\) and \(K_c,K_s\). On the entire \(R\)-even subspace \(\{\phi:\phi\circ R=\phi\}\), \(\mathcal{A}\phi=0\) and hence \(K_c=K_s\). Consequently, both leading kinetic spin-down signals in Eq.~\eqref{eq:kinetic} vanish identically for all finite \(\tau\ge 0\) and all \(h\in\mathbb{R}\). By contrast, the \(R\)-odd sector is not degenerate between channels: the energy vertex \(e\) and heat-current vertex \(ev\) are \(R\)-odd, and \((ev,[(z+K_c)^{-1}-(z+K_s)^{-1}]ev)_w>0\) strictly for all \(z\ge 0\).
\item \emph{Strict splitting at every nonzero doping.} At every fixed \(\mu\neq 0\) (\(r\neq 1/2\)), the continuous null space collapses to constants: \(\ker\mathcal{A}\cap C(\mathbb{T}^3)=\{\text{constants}\}\) (Eq.~(C3)). As a result:
(a) the initial Born relaxation rates \(\gamma_\alpha=(v,K_\alpha v)_w/(v,v)_w\) satisfy \(\gamma_s>\gamma_c\) (with \(\gamma_s-\gamma_c\) of order \((\Delta n)^2\) near half filling), so on the kinetic scale the down-spin kick current leaves zero with positive slope \(+\frac12\beta(v,(K_s-K_c)v)_w>0\) while for \(h\ne0\) the ordinary released down-spin density at the crest becomes negative as \(F_c-F_s=-h^2(v,(K_s-K_c)v)_w\tau^3/(6W)+O_h(\tau^4)\); and
(b) for every nonzero continuous inversion-odd vertex \(j\) and every \(z\ge 0\),
\begin{equation}
\bigl(j,(z+K_c)^{-1}j\bigr)_w > \bigl(j,(z+K_s)^{-1}j\bigr)_w.
\label{eq:inv_order}
\end{equation}
\end{enumerate}
\end{theorem}

\emph{Reconciling the two time scales at half filling.}---Theorems~\ref{thm:micro}, \ref{thm:kinetic}, and~\ref{thm:channel} are simultaneous predictions of one interacting half-filled Gibbs state. Equation~\eqref{eq:impulse} gives strict positivity at every fixed \(\lambda>0\); for small \(\lambda\), Proposition~\ref{prop:sign} gives \(M_c-M_s=4b_\beta\lambda^3+O_\beta(\lambda^4)>0\): a microscopic second derivative at fixed \(s=0\). Equation~\eqref{eq:kinetic} instead takes the \(\lambda\to 0^+\) limit of the responses themselves at fixed \(\tau=\lambda^2 s\); differentiating that limit at \(\tau=0^+\) does not recover the microscopic Taylor coefficients (indeed, every microscopic first derivative vanishes, whereas the limiting kinetic current has a nonzero right derivative off half filling). Furthermore, Eq.~\eqref{eq:kinetic} gives absolute accuracy at fixed filling, not relative accuracy inside the shrinking \(O(\sqrt{\lambda})\) sign-flip interval~\eqref{eq:flip}. Note also that a spin-balanced momentum-independent occupation cancels \(\mathcal{A}\) on the \(R\)-even sector at \emph{every} density (as in the infinite-temperature product states of Refs.~\cite{Wen2026Kinetic,Wen2027Echo}), whereas at finite \(\beta\) the cancellation is protected specifically by half-filled \(R\)-reflection symmetry.

\emph{Decisive proof idea} (Supplemental Material Secs.~C1--C3).---The collision invariants follow from Spohn's proposition~\cite{Spohn2006}, and compactness of the gain operators together with a uniform positive minimum of the loss yields the spectral gaps and continuity of \(u=(z+K_s)^{-1}j\) for continuous odd \(j\) (including \(z=0\)). At half filling, substituting \(k\mapsto R(k+p)\) in Eq.~\eqref{eq:factor} preserves the measure and reverses the increment of every \(R\)-even test. Off half filling, the first sine harmonic in \(p_x\) of \(\mathcal{A}v\) is strictly nonzero (Eq.~(C2)), proving \(\gamma_s>\gamma_c\) directly. To establish the full inverse inequality~\eqref{eq:inv_order} beyond a single fitted lifetime~\cite{Kovacevic2025}, we Fourier-transform \(\mathcal{A}\phi=0\) in \(u\), parametrize \(p=\Pi-2x,\ k=x+h\), and hold \(y=x+h\) fixed during stationary phase so no derivatives hit the merely continuous test \(\phi\). The leading term forces \(R\)-evenness; the next term yields \([(\log g)'(e)+(\log g)'(-e)]\sum_l\tan x_l\,\partial_l\phi=0\), whose prefactor vanishes only at \(\mu=0\). In sine coordinates \(y_l=\sin x_l\), the field becomes radial \(y\cdot\nabla_y\), forcing constancy in every box of fixed cosine signs and hence everywhere by continuity. Inserting \(u=(z+K_s)^{-1}j\) into the charge variational maximum then yields \((j,[(z+K_c)^{-1}-(z+K_s)^{-1}]j)_w\ge 2\pi\|\mathcal{A}u\|^2>0\) (Eq.~(C4)).

Equation~\eqref{eq:inv_order} orders the exponentially weighted (Laplace) integrals of the current responses, including the kinetic dc integral \(z=0\) and---by Theorem~\ref{thm:kinetic}(3)---the microscopic Abel conductivities at sufficiently small \(\lambda\) along \(z\log\log(1/\lambda)\to\infty\). It does not order the time traces at every instant or the conductivity at every real frequency.

\section{Diffusive Mode Mixing and Biased Pure-Mode Selection}

Even though Theorem~\ref{thm:channel} establishes a strictly faster initial kinetic spin relaxation rate and a smaller spin transport integral at every nonzero doping, particle \emph{density} can still outlive spin density at long wavelengths because the particle sector couples to conserved energy while balanced spin does not.

Introduce the conserved number and heat vertices \(b=(1,e-\mu)\) and the \(2\times 2\) susceptibility and Onsager matrices (alongside the scalar spin diffusivity)
\begin{align}
G_{ij} &= (b_i,b_j)_w,
\qquad L^\alpha_{ij} = (v b_i,K_\alpha^{-1} v b_j)_w,
\notag\\
D_s &= L^s_{00}/W,
\qquad D_{\mathrm{iso}} = L^c_{00}/W.
\label{eq:diff_mat}
\end{align}
Here \(D_{\mathrm{iso}}\) is the isothermal particle diffusivity. Note that the thermal conductivity at zero particle current uses the Schur complement \(L^c_{11}-(L^c_{01})^2/L^c_{00}\), not the slower diffusive eigenvalue \(d_-\) below. In physical units, for thermodynamic forces \((-\nabla\mu_{\mathrm{phys}},-\nabla T/T)\), multiply \(L^c_{00}\) (and \(L^s_{00}\) for the conjugate spin force) by \(2\beta(J/U)^2 a^{2-d}/\hbar\), include one extra factor of \(J\) per heat index, and divide the heat Schur complement by \(T\) to obtain the coefficient of \(-\nabla T\); physical diffusivities multiply Eqs.~\eqref{eq:diff_mat}--\eqref{eq:diff_modes} by \(a^2 J^3/(\hbar U^2)\).

\begin{theorem}[Diffusive reduction, late crossing criterion, and biased pure-mode selection, \(d=3\)]
\label{thm:diffusive}
Hold the diffusive time \(\theta=h^2\tau\) fixed on compact intervals, taking \(h\to 0\) either after Eq.~\eqref{eq:kinetic} or jointly with \(\lambda\to 0^+\) under \(h^2\log\log(1/\lambda)\to\infty\).
\begin{enumerate}
\item \emph{Ordinary isothermal release.} Suppressing limiting arguments,
\begin{align}
F_s &= e^{-D_s\theta},
\notag\\
F_c &= \frac{\bigl[G\exp(-\theta G^{-1}L^c)\bigr]_{00}}{W}
= p e^{-d_-\theta}+(1-p)e^{-d_+\theta},
\label{eq:diff_modes}
\end{align}
where \(d_-\le d_+\) are the generalized eigenvalues of \((L^c,G)\) and, for \(d_-<d_+\), \(p=(d_+-D_{\mathrm{iso}})/(d_+-d_-)\) is the squared normalized density projection onto the slower mode (reducing to a single exponential if \(d_-=d_+\)). Spin exchange decouples spin from scalar heat at balance (in contrast to magnetized gases~\cite{Mravlje2022}). At half filling, reflection parity decouples density from heat and gives \(F_c=F_s\), with \(D_s=D_{\mathrm{iso}}\). Which of the two particle-sector modes is slower depends on their rates. At every fixed nonzero doping, \(D_{\mathrm{iso}}>D_s\) by Theorem~\ref{thm:channel}, so the down-spin fraction \(\delta n_\downarrow(\theta)/\delta n_\uparrow(0)=(F_c-F_s)/2\) starts with negative slope \((D_s-D_{\mathrm{iso}})/2<0\); it becomes positive at later \(\theta>0\) if and only if \(p>0\) and \(d_-<D_s\), in which case the limiting curve has a unique positive-time zero (Eq.~(C6)).
\item \emph{Energy-biased preparation and pure-mode selection.} Equilibrate the balanced gas under a site potential combined with an up-spin bond-hopping modulation of strength \(\eta\), and switch both off at \(s=0\):
\begin{align}
\delta H &= -\epsilon\Bigl[(1-\eta\bar e)\sum_i\cos(q\cdot i)\,n_{i\uparrow}
\notag\\
&\quad -\eta\sum_{\langle i,j\rangle}\cos\!\bigl(q\cdot(i+j)/2\bigr)\,B_{ij,\uparrow}\Bigr],
\notag\\
b_\eta &= 1+\eta(e-\bar e),
\notag\\ \bar e &= W^{-1}\int e\,w\,dk = \mu + G_{01}/W.
\label{eq:bias_H}
\end{align}
The midpoint bond phase makes the momentum-space hopping vertex exactly \(e(k)\) between \(k-q/2\) and \(k+q/2\), and \((1,b_\eta)_w=W\) keeps the limiting initial densities per unit source fixed at \(\beta W\) for spin-up and zero for spin-down regardless of \(\eta\) (at fixed nonzero coupling, matching those amplitudes exactly generally requires calibrating both site fields). Although the initial spin-energy deviation can be \(O(1)\), it feeds only \(O(|h|)\) into the slow spin coordinate (Eq.~(C5)) while Eq.~(K10) controls the mixed spectral tail; hence the diffusive spin contrast \(F_s=e^{-D_s\theta}\) is strictly independent of \(\eta\). Set
\begin{align}
B &= \frac{L^c_{01}-(G_{01}/W)L^c_{00}}{W},
\qquad \eta_\pm = \frac{d_\pm-D_{\mathrm{iso}}}{B},
\notag\\
\frac{\delta n_\downarrow(\theta)}{\delta n_\uparrow(0)}
&= \frac{e^{-d_\pm\theta}-e^{-D_s\theta}}{2}
\qquad (\eta=\eta_\pm,\ B\neq 0).
\label{eq:bias_select}
\end{align}
If \(B=0\), the detected particle contrast is independent of \(\eta\); if \(B\neq 0\), setting \(\eta=\eta_\pm\) isolates each pure particle-heat eigenmode, producing opposite spin-down signs at any common positive diffusion time precisely when \(p>0\) and \(d_-<D_s\).
\end{enumerate}
\end{theorem}

\emph{Proof idea} (Supplemental Material Secs.~C4 and~K6).---Decomposing the kinetic evolution \(\dot f=(ihv-K)f\) onto the collision kernel \(P\) and its orthogonal complement \(Q=1-P\) (where \(K|_Q\) has spectral gap \(g_*>0\) and inversion gives \(PvP=0\)) yields the slow generator \(-PvQ(K|_Q)^{-1}QvP\) up to \(O(|h|)\) via Duhamel expansion. In the two-dimensional particle basis \(b=(1,e-\mu)\), this acts as \(-G^{-1}L^c\) on potential coefficients and reproduces the two-mode decay~\cite{Ulaga2023} (Eq.~(21)). For the biased preparation~\eqref{eq:bias_H}, propagating the \(O(1)\) spin-energy component \(y(0)\) first under the gapped \(Q\)-generator and restoring coupling to \(P\) by Duhamel bounds its imprint on the density readout by \(|h|\,\|PvQ\|\,\|y(0)\|/g_*\) (Eq.~(C5)), while the total-variation tail bound (K10) carries the result to the microscopic Gibbs state. Set \(v_e=(e-\bar e,e-\bar e)_w/W\). In the orthonormal particle-heat basis the symmetric diffusion matrix has first row \((D_{\mathrm{iso}},B/\sqrt{v_e})\), whose eigenvector equations immediately yield Eq.~\eqref{eq:bias_select}. Strict convexity of \(F_c/F_s\) gives uniqueness of the unbiased crossing (Eq.~(C6)).

\begin{table*}[t]
\caption{Calculated cubic-lattice kinetic projections and diffusive parameters for a uniform gas at the four doped \((r,k_{\mathrm{B}}T/J)\) coordinates near the uniform theoretical markers in Ref.~\cite{Anderson2019} (Fig.~S9), plus a half-filled control at the first doped temperature. Columns 3--4 list the initial Born projections \(\gamma_\alpha/r\) in units of \(rU^2/(\hbar J)\) (here \(r\) is per spin); columns 5--9 list the dimensionless kinetic diffusivities and slower-mode weight of Eqs.~\eqref{eq:diff_mat}--\eqref{eq:diff_modes} from the 22-function (\(P=5\), cutoff \(10\), grid \(N=32\)) quadrature of Supplemental Material Sec.~D2. Note that \(D_{\mathrm{iso}}>D_s\) off half filling is proved analytically (Theorem~\ref{thm:channel}), whereas the values and the ordering \(d_-<D_s\) come from quadrature.}
\label{tab:cubic_rates}
\begin{ruledtabular}
\begin{tabular}{rrrrrrrrr}
\(r\) & \(k_{\mathrm{B}}T/J\) & \(\gamma_c/r\) & \(\gamma_s/r\) & \(D_{\mathrm{iso}}\) & \(D_s\) & \(d_-\) & \(d_+\) & \(p\) \\
\colrule
0.50 & 1.208 & 0.15104 & 0.15104 & 28.25 & 28.25 & 24.68 & 28.25 & 0 \\
0.20 & 1.208 & 0.17994 & 0.21451 & 61.64 & 49.43 & 40.38 & 66.89 & 0.198 \\
0.15 & 1.227 & 0.17115 & 0.21908 & 87.27 & 64.41 & 52.29 & 94.31 & 0.168 \\
0.10 & 1.240 & 0.15543 & 0.21945 & 144.46 & 95.40 & 78.05 & 153.38 & 0.118 \\
0.05 & 1.150 & 0.11263 & 0.19651 & 386.22 & 203.91 & 176.73 & 394.22 & 0.0368 \\
\end{tabular}
\end{ruledtabular}
\end{table*}

\emph{Numerical predictions for a uniform cubic gas.}---To evaluate the kinetic rates and diffusive eigenmodes quantitatively, Supplemental Material Sec.~D2 solves the inverse collision problem in odd axial harmonic bases via Fourier-time quadrature (Eqs.~(D1)--(D2)). Extending the initial-rate comparison of Ref.~\cite{Wen2027Echo} (Table~V and Supplement~C3), Table~\ref{tab:cubic_rates} reports kinetic projections and diffusivities at the four doped \((r,k_{\mathrm{B}}T/J)\) coordinates near the uniform theoretical markers of Ref.~\cite{Anderson2019} (Fig.~S9), together with a half-filled control at the first doped temperature. At half filling (\(r=0.50\)), the slower eigenvalue \(d_-=24.68\) is pure heat with \(p=0\)---explicitly realizing the dormant \(R\)-odd sector---while \(D_s=D_{\mathrm{iso}}=28.25\). At all four doped coordinates, the numerical solutions yield \(d_-<D_s<D_{\mathrm{iso}}\).

Although Theorem~\ref{thm:diffusive} guarantees a late unbiased sign reversal whenever \(p>0\) and \(d_-<D_s\), our numerical solutions show that this crossing is accompanied by very little remaining contrast: at \(r=0.20\), the unbiased down-spin fraction reaches an early negative extremum of \(-3.735\%\) at \(\theta=0.016615\) (\(D_s\theta\simeq 0.821\)) and crosses zero only at \(\theta_{\mathrm{cross}}\simeq 0.174644\) (\(D_s\theta_{\mathrm{cross}}\simeq 8.63\)), where only \(1.78\times 10^{-4}\) of the initial contrast remains; at \(r=0.05\), the remaining contrast at crossing is \(1.74\times 10^{-11}\) (Sec.~D2).

The biased protocol~\eqref{eq:bias_H}--\eqref{eq:bias_select} overcomes this exponential suppression by producing \emph{opposite signs at the same spin diffusion time}. Figure~\ref{fig:biased_release} plots the calculated cubic two-mode prediction at \(r=0.20\) and \(k_{\mathrm{B}}T/J=1.20782749\) (\(\bar e=-1.71830\)) from the 22-function (\(P=5\), cutoff \(10\), grid \(N=32\)) calculation of Sec.~D2, comparing the two reselected pure-mode preparations against ordinary release (\(\eta=0\)). At one spin diffusion time \(D_s\theta=1\) (marked by dots), the two biased preparations yield opposite down-spin fractions of \(+3.70\%\) and \(-5.47\%\), versus \(-3.66\%\) for ordinary release. Table~\ref{tab:bias_check} tests robustness against basis and quadrature refinement: holding the rounded biases \(\eta=+1.249,-0.308\) and time \(\theta=1/49.43007235\) fixed in an independent 50-function (\(P=7\), cutoff \(14\), 40-midpoint) calculation that retains both particle modes shifts the predicted down-spin fractions by less than \(10^{-4}\) (Sec.~D2 gives full cutoff and grid variations). Whereas \(D_{\mathrm{iso}}>D_s\) is a proved theorem, the relative ordering \(d_-<D_s\) and the values in Tables~\ref{tab:cubic_rates}--\ref{tab:bias_check} and Fig.~\ref{fig:biased_release} are numerical predictions of the cubic collision equation.

\begin{figure}[t]
\centering
\IfFileExists{Result.pdf}{\includegraphics[width=\linewidth]{Result.pdf}}{}
\caption{Calculated cubic-lattice diffusive down-spin fraction \(\delta n_\downarrow/\delta n_\uparrow(0)\) (in percent) versus dimensionless time \(D_s\theta\) at \(r=0.20\) and \(k_{\mathrm{B}}T/J=1.20782749\) (header rounded to \(1.208\)), from the 22-function (\(P=5\), time cutoff \(10\), grid \(N=32\)) quadrature of Supplemental Material Sec.~D2. Solid (teal) and dash-dotted (orange) curves show the pure-mode predictions of Eq.~\eqref{eq:bias_select} for the slow and fast modes, respectively, with biases \(\eta_-\simeq +1.24926638\) and \(\eta_+\simeq -0.30817325\) (labels printed rounded to four decimals); the dashed (slate) curve shows ordinary isothermal release (\(\eta=0\), Eq.~\eqref{eq:diff_modes}). Dots on the slow, ordinary and fast curves mark one spin diffusion time \(D_s\theta=1\) (\(\theta=1/D_s\simeq 0.02023\)), giving \(+3.70\%\), \(-3.66\%\), and \(-5.47\%\). The unbiased crossing lies far off scale at \(D_s\theta_{\mathrm{cross}}\simeq 8.63\) (remaining contrast \(1.8\times 10^{-4}\)). For the independent 50-function fixed-setting check, see Table~\ref{tab:bias_check}.}
\label{fig:biased_release}
\end{figure}

\begin{table}[t]
\caption{Calculated biased down-spin fractions \(\delta n_\downarrow/\delta n_\uparrow(0)\) at \(r=0.20\), \(k_{\mathrm{B}}T/J=1.20782749\), \(\bar e=-1.71830\), evaluated at one spin diffusion time \(\theta=1/49.43007235\) (Supplemental Material Sec.~D2). The contrasts \(F_s,F_c\) refer to the 22-function (\(P=5\)) calculation, which uses unrounded pure-mode biases (rounded to three decimals in column~1); the independent 50-function (\(P=7\), cutoff \(14\)) column holds the displayed rounded biases and \(\theta\) fixed while allowing both particle modes to contribute via Eq.~(D3).}
\label{tab:bias_check}
\begin{ruledtabular}
\begin{tabular}{rrrrr}
\(\eta\) & \(F_s\) & \(F_c\) & 22-fn. & 50-fn. \\
\colrule
\(+1.249\) & 0.368 & 0.442 & \(+0.036978\) & \(+0.036913\) \\
\(-0.308\) & 0.368 & 0.258 & \(-0.054730\) & \(-0.054713\) \\
\end{tabular}
\end{ruledtabular}
\end{table}

\section{Square-Lattice Collision Equation and Matched Comparisons}

Before comparing with two-dimensional finite-\(U\) calculations and cold-atom experiments, we record what survives for the two-dimensional linearized collision equation~\eqref{eq:collision} itself.

\begin{proposition}[Square-lattice linearized collision equation, \(d=2\)]
\label{prop:2d}
Consider the linearized elastic Born collision forms \(K_c,K_s\) defined by Eq.~\eqref{eq:collision} on the two-dimensional torus \(\mathbb{T}^2\) at fixed \(0<\beta<\infty\) and \(0<r<1\).
\begin{enumerate}
\item Both forms define bounded nonnegative operators on \(L^2(\mathbb{T}^2,w\,dk)\) with spectral gaps on the inversion-odd subspace, so the odd inverses \((z+K_\alpha)^{-1}\) exist for all \(z\ge 0\).
\item At half filling (\(\mu=0\)), \(K_c\) and \(K_s\) coincide on the entire \(R\)-even subspace, giving identical density and current evolutions for ordinary probes.
\item At every fixed nonzero doping (\(\mu\neq 0\)), the initial Born relaxation rates split strictly (\(\gamma_s>\gamma_c\)). For every nonzero continuous inversion-odd vertex \(j\) and all \(z\ge 0\), \((j,(z+K_c)^{-1}j)_w\ge(j,(z+K_s)^{-1}j)_w\), with strict inequality outside at most a countable set of chemical potentials at each fixed temperature.
\end{enumerate}
\end{proposition}

\emph{Proof idea and open problem} (Supplemental Material Sec.~C5).---The two-axis Fourier transform of the unweighted square-lattice loss decays as \(O(|t|^{-5/4})\) via large-argument \(J_0\) asymptotics and a fourth-order van der Corput partition, yielding a bounded operator; a rectangle identity on constant-energy shells proves absence of odd invariants, and compact regular patches yield the odd gap. Real analyticity of the Fourier coefficients \(\widehat g(R)\) in \(\mu\), together with their nonvanishing in the dilute Bessel asymptotics, forces \(\ker\mathcal{A}\) to be trivial on odd solutions outside a countable set of exceptional chemical potentials (the remaining exceptional nonzero values are unresolved). Critically, Proposition~\ref{prop:2d} analyzes the linearized collision equation alone; deriving it from two-dimensional microscopic Hubbard dynamics remains open.

To compare our results cleanly against the literature, we separate \emph{digitized estimates} extracted from published finite-\(U\) numerical plots, \emph{finite-temperature experimental measurements}, and our \emph{calculated} weak-coupling predictions (all coordinates and error propagations are tabulated in Supplemental Material Secs.~D3--D4).

\emph{Digitized estimates from matched finite-\(U\) square-lattice calculations.}---Twisted-boundary finite-temperature Lanczos (FTLM) calculations on a \(4\times 4\) cluster~\cite{Ulaga2021} (Secs.~II--VII, Figs.~1--6) observe low-frequency spin enhancement and charge depletion upon cooling; the common optical sum rule \(\pi K_x\) permits this spectral redistribution while the bare current bubble misses it. Digitizing the matched static susceptibilities in Fig.~1(e) of Ref.~\cite{Ulaga2021} (after multiplying both curves by four to match our \(n_c,n_s\) convention, and cross-checking against the author preprint layout in Sec.~D3) yields \(X_c^{-1}-X_s^{-1}\simeq 11.91\) at \((U/J,k_{\mathrm{B}}T/J)=(10,4.6)\) (author-version stroke-width range \(11.38\text{--}12.47\)) and \(38.35\) at \((20,4.6)\) (range \(35.72\text{--}41.27\)), both cleanly above the exact half-filled lower bounds \(\lambda=10\) and \(20\) of Theorem~\ref{thm:micro}. At \((20,10.1)\), the digitized gap \(23.36\) (range \(21.18\text{--}25.75\)) likewise exceeds \(20\), whereas at \((10,10.1)\) the digitized range \(9.02\text{--}11.85\) straddles \(10\) and is graphically unresolved. Note that a single generic complex twist breaks real hopping, so this comparison treats the twist average as a bulk estimate; likewise, their doped comparison \(D_s<D_c\) (Fig.~4(a)) refers to the isothermal ratio \(\sigma_c/X_c\), not the late two-mode rate \(d_-\).

Independently, real-time numerical linked-cluster expansion (NLCE) data~\cite{Pham2026} (Eqs.~(2)--(6), (9)--(10), Fig.~3(c,d)) allow a direct short-time check of Theorem~\ref{thm:micro} without low-frequency continuation. Using \(M_\alpha=-2\partial_s\ImPart Y_\alpha(0)\) for the unhalved current correlator \(Y_\alpha(s)=\langle j_\alpha(s)j_\alpha(0)\rangle/V\) and Richardson-extrapolating the digitized solid curves at \(U/J=8\) and half filling (Sec.~D3) gives \(M_c-M_s\simeq 9.6\) at \(k_{\mathrm{B}}T/J=0.49\) and \(3.72\) at \(k_{\mathrm{B}}T/J=1.00\) (corresponding to \(B_*\simeq 0.116\)), both resolved above the propagated stroke-width uncertainties (\(1.80\) and \(0.90\)). At \(k_{\mathrm{B}}T/J=2.05\) and \(3.90\), the central estimates (\(0.77\text{--}0.84\) and \(0.12\)) remain positive but fall below graphical resolution.

\emph{Finite-temperature measured experimental points.}---In the half-filled square-lattice box of Ref.~\cite{Nichols2019} (entropy \(1.1(1)\,k_{\mathrm{B}}\) per particle), two same-sign unequal magnetic tilts generated a spin gradient at nearly flat total density, and central spin current was inferred from left-minus-right imbalance (Eq.~(2), Figs.~1--4, S1--S5). At \(J/U=0.079(5)\), the relaxation time scaled as \(L^{2.1(6)}\); for \(J/U<0.09\), constrained fits gave \(\hbar D_s/a^2=6.2(5)J^2/U\) and \(\hbar\sigma_{S^z}=0.28(2)J/U\) (multiply conductivity by four in our convention). For \(U\gg J\), the singlet on a singly occupied bond couples to two doubly occupied intermediates with magnitude \(\sqrt{2}J\) each, lowering its energy by \(4J^2/U\) relative to the triplet and enabling spin exchange without net particle motion; however, the exchange-only estimate at \(k_{\mathrm{B}}T\gg 4J^2/U\) is only \(\approx 1.6J^2/U\)~\cite{Nichols2019} (Eq.~(3)), below the measured fit. Thermally mobile holes and doublons also allow first-order hopping. In the half-filled atomic limit, \(X_s=\beta/(1+e^{-\beta\lambda/2})\) and \(X_c=\beta/(1+e^{\beta\lambda/2})\), illustrating how a falling charge susceptibility can accompany a large inferred diffusivity even at small particle conductivity.

In the doped square-lattice grating experiment of Ref.~\cite{Brown2019} (\(n=0.82(2)\), \(U/J=7.4(8)\), Figs.~1--4), a \emph{common} sinusoidal potential drove both components, one imaged species was doubled, and compressibility was measured separately. At the first density zero of the underdamped wave at the lowest temperature, a nearest-neighbor correlation check resolved no temperature modulation; this constrains sensitivity at that crossing rather than ruling out thermoelectric mixing generally. For reference, the two-dimensional FTLM modeling of Ref.~\cite{Ulaga2023} (Figs.~3--7) at \(U/J=7.5, n=0.85\) finds unmixed heat and particle diffusivities crossing near \(k_{\mathrm{B}}T/J=3\), with mixed-mode fits shifting inferred resistivity by roughly \(10\%\). Because Refs.~\cite{Nichols2019} and~\cite{Brown2019} differ in filling, preparation, and observables, subtracting their diffusivities does not realize the matched single-preparation difference~\eqref{eq:readout}.

In the cubic optical-lattice experiment of Ref.~\cite{Anderson2019} (Figs.~1--3, Supplemental Material S1, S2, S5), a common trap displacement drives both species and measures the global number current \(N_{\mathrm{atoms}}\,dR_x/dt\) against a finite-time Fourier floor (\(18(3)\,\mathrm{s}^{-1}\); polarized reference \(36(4)\,\mathrm{s}^{-1}\)). Separately from those trapped measurements, Ref.~\cite{Anderson2019} (Fig.~S9, Eqs.~(S60)--(S86)) plots uniform cubic Born damping rates. Digitizing the four Fig.~S9 theoretical marker centers (Sec.~D4) gives particle rates lying \(0.00049\text{--}0.00382\) above our calculated \(\gamma_c/r\) values in Table~\ref{tab:cubic_rates}---smaller than the vertical marker radius (\(0.00437\)) but larger than our quadrature sensitivity (\(<1.6\times 10^{-6}\)). Supplemental Material Sec.~D4 distinguishes this small unresolved offset from the reversed sign in Eq.~(S66) of Ref.~\cite{Anderson2019} noted in Ref.~\cite{Wen2027Echo} (Supplement~C3). That sign would invert the entire linearized collision integral. Neither the spin relaxation column nor the biased sign-selection pair was measured in Ref.~\cite{Anderson2019}.

\emph{Criteria for a matched single-preparation experiment.}---A clean test of Theorem~\ref{thm:micro} requires an up-spin kick duration and early time sampling that resolve both \(\hbar/J\) and \(\hbar/U\); fitting through interaction-scale oscillations contaminates the \(s^2\) curvature with later dynamics. Testing Eqs.~\eqref{eq:diff_modes}--\eqref{eq:bias_select} requires measuring both initial species amplitudes and subsequent profiles across several long wavelengths at identical temperature and geometry (accounting for wall-mode sums in a finite box).

\section{Frequency Resolution and the Open Fixed-\texorpdfstring{\(U\)}{U} DC Question}
\label{sec:freq}

Why do low-frequency transport extractions remain sensitive to spectral modeling even when exact short-time moments are known? In the half-filled square lattice, the experimental spin diffusivity and conductivity of Ref.~\cite{Nichols2019} exceed earlier linked-cluster estimates by roughly a factor of two~\cite{Ulaga2021} (Fig.~5), and the recent NLCE comparison in Ref.~\cite{Pham2026} (Fig.~11) depends strongly on how unresolved spectral weight broadened on the superexchange scale is continued beyond the directly accessible window of \(1.5\text{--}2\,\hbar/J\) (see also the up to \(30\%\) truncation discrepancy between real- and imaginary-part dc reconstructions around Fig.~S5 and Eqs.~(S17)--(S18) of Ref.~\cite{Nichols2019}).

Knowing the exact optical area \(\pi K_x\) and second moment \(M_\alpha\) cannot fix the zero-frequency conductivity. Indeed, narrowing a symmetric central peak at fixed area decreases its second moment, which can be restored identically without changing the total weight by transferring an arbitrarily small positive weight \(w\) from a symmetric pair at \(\pm\omega_1\) to a pair at \(\pm\omega_2\) with \(\omega_2>\omega_1>0\), adding \(w(\omega_2^2-\omega_1^2)\) to the second moment whenever positive donor weight exists.

The same sensitivity separates our controlled weak-coupling Abel limit (Theorem~\ref{thm:kinetic}(3)) from a fixed-coupling dc theorem. Consider a hypothetical spectral feature of scaled area \(\lambda^2\) and scaled width \(\lambda^4\) centered at \(\omega=0\). Across the entire controlled Abel window \(z\downarrow 0\) with \(z\log\log(1/\lambda)\to\infty\), its contribution to the Abel integral is bounded by \(\lambda^2/z\to 0\) and disappears completely; yet evaluated at \(\omega=0\) before sending \(\lambda\to 0\), its height in scaled frequency units is of order \(\lambda^{-2}\), compared with an order-one regular kinetic background. Whether such narrow sub-kinetic weight exists in the bulk repulsive Hubbard spectrum at fixed \(U>0\) is unknown.

In summary, one spin-selective drive applied to a balanced interacting Hubbard gas separates three distinct transport mechanisms across scales: a fixed-\(U\) local bond moment fixing the microscopic negative sign at half filling (Theorem~\ref{thm:micro} and Proposition~\ref{prop:sign}); a half-filled reflection symmetry of energy-conserving collisions forcing complete leading kinetic cancellation on the \(R\)-even sector while leaving \(R\)-odd heat dormant and producing strict channel splitting off half filling (Theorems~\ref{thm:kinetic}--\ref{thm:channel} and Proposition~\ref{prop:2d}); and conserved particle-heat mode mixing allowing opposite spin-down density signs to be selected at one common diffusion time (Theorem~\ref{thm:diffusive}). Resolving the volume-first fixed-\(U\) dc ordering beyond the controlled Abel window remains an open problem.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing numerical computing services and AI infrastructure. The \href{https://zenodo.org/records/25911949/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25911949}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations and to the numerical experiments. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\raggedright
\end{document}